\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amssymb,mathtools,booktabs,xcolor,hyperref}
\hypersetup{colorlinks,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremAp}{Theorem A$'$}
\newtheorem*{propB}{Proposition B}
\newtheorem*{theoremApp}{Theorem A$''$}
\newtheorem*{propBp}{Proposition B$'$}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\rough}{\mathcal R}
\newcommand{\heur}{\textsf{[heuristic]}}

\title[M\"obius cancellation in Bombieri's asymptotic sieve]{M\"obius cancellation in Bombieri's asymptotic sieve:\\ global cancellation does not force primes, cancellation at level $x^{\alpha}$ does}
\author{Jasper Reichardt}
\date{Draft, 9 December 2026}

\begin{document}

\begin{abstract}
Ford (2005) asked whether a non-negative sequence with level of distribution $x^{\nu}$ and strong global M\"obius
cancellation, $\sum_{n\le x}a_n\mu(n)\ll_B x(\log x)^{-B}$, must have the expected number of primes. He settled the
analogous question for the generalised von Mangoldt sums $\Lambda_k$, $k\ge 2$, and left the case of primes ($k=1$)
open. We give a sequence $0\le a_n\le 2$ that has level of distribution $x^{\nu}$ for every $\nu<1$ and the global
M\"obius cancellation, and that vanishes on every large prime. A two-scale variant keeps M\"obius cancellation in all
progressions $0 \bmod d$ with $d\le x^{1/(7\log\log x)}$. In the other direction we note that, in Bombieri's regime,
M\"obius cancellation in the progressions $0\bmod d$ for $d\le x^{\alpha}$, with any fixed $\alpha>0$, forces the
prime number theorem for the sequence. This is a transfer of a mechanism of Murty and Vatwani. So the threshold for the level of
the M\"obius information lies between $x^{1/(7\log\log x)}$ and $x^{\alpha}$.
\end{abstract}

\maketitle

\section{The question}

Let $(a_n)$ be non-negative reals and $A_d(x)=\sum_{n\le x,\,d\mid n}a_n$. We work in the normalisation $A(x)=x$,
$g(d)=1/d$, in which the regularity conditions of Bombieri's asymptotic sieve are trivially satisfied \cite[p.~2]{Fo05}.
Following Ford \cite{Fo05} we consider:
\begin{itemize}
\item[$R(\nu)$:] $\displaystyle\sum_{d\le x^{\nu}}\Bigl|A_d(x)-\frac{x}{d}\Bigr|\ll_{\nu,B}\frac{x}{(\log x)^{B}}$ for every $B>0$, the sum running over all $d\le x^\nu$;
\item[(1.6):] $\displaystyle P(x):=\sum_{n\le x}a_n\mu(n)\ll_B \frac{x}{(\log x)^{B}}$ for every $B>0$;
\item[(1.3):] $S_k(x):=\sum_{n\le x}a_n\Lambda_k(n)\sim kx(\log x)^{k-1}$, where $\Lambda_k=\mu*\log^k$. For $k=1$ this is $S_1(x)\sim x$.
\end{itemize}
Ford asked whether, for each $\nu<1$, there are sequences satisfying $R(\nu)$ and (1.6) but failing (1.3)
\cite[p.~3]{Fo05}. He constructed such sequences failing (1.3) for every $k\ge 2$ \cite[Thm.~2]{Fo05}, noted that
``these sequences do satisfy (1.3) for $k=1$'', and wrote: ``We cannot as yet answer this question entirely.''

\begin{theoremA}
There is a sequence $(a_n)$ such that:
\begin{enumerate}
\item[(i)] $0\le a_n\le 2$ for all $n$;
\item[(ii)] $a_p=0$ for every sufficiently large prime $p$; hence $S_1(x)\ll\sqrt x$;
\item[(iii)] $R(\nu)$ holds for every $\nu<1$;
\item[(iv)] $P(x)\ll_B x(\log x)^{-B}$ for every $B>0$.
\end{enumerate}
\end{theoremA}

So $R(\nu)$ for every $\nu<1$ together with (1.6) does not imply (1.3) for $k=1$, even for bounded sequences.

\begin{corollary}\label{cor:all-k}
For each $\nu<1$ there is a sequence $0\le c_n\le 2$ satisfying $R(\nu)$ and (1.6) and failing (1.3) for every $k\ge1$.
\end{corollary}

\begin{proof}
Let $(b_n)$ be Ford's sequence from \cite[Thm.~2]{Fo05}. It satisfies $R(\nu)$ and (1.6) and fails (1.3) for every
$k\ge2$ (Theorem~2), and it satisfies (1.3) for $k=1$ \cite[p.~3]{Fo05}. By the construction in \cite[\S2]{Fo05},
(2.3)--(2.4), it has $0\le b_n\le 2$ and is normalised by $A(x)=x$, $g(d)=1/d$. Let $(a_n)$ be as in Theorem~A and
put $c_n=(a_n+b_n)/2$.
\begin{itemize}
\item $R(\nu)$, (1.6) and the bounds pass to averages.
\item For $k=1$: $S_1^c(x)\sim x/2$.
\item For $k\ge2$: $(a_n)$ satisfies $R(\nu)$ for every $\nu<1$, so Bombieri's theorem, in the form quoted in
\cite[pp.~1--2]{Fo05}, gives (1.3) for $S_k^a$. Since $S_k^b$ fails (1.3), so does $S_k^c$. \qedhere
\end{itemize}
\end{proof}

\section{Notation and construction}

Throughout:
\begin{itemize}
\item $p$ denotes a prime; $\lambda$ is Liouville's function and $\mu$ is M\"obius' function;
\item $L(v)=\sum_{k\le v}\lambda(k)$ and $M(v)=\sum_{k\le v}\mu(k)$;
\item for $y\ge2$, $n$ is \emph{$y$-rough} if all its prime factors exceed $y$ (so $1$ is $y$-rough);
\item $V(y)=\prod_{p\le y}(1-1/p)$;
\item $\Phi(t,y)$ is the number of $y$-rough $n\le t$, and $\Phi_\lambda(t,y)=\sum_{n\le t,\ n\ y\text{-rough}}\lambda(n)$;
\item $Q(t,y)$ is the number of squarefree $y$-rough $n\le t$, and $Q(t)$ the number of squarefree $n\le t$.
\end{itemize}

For $j\ge1$ let $X_j=2^j$, $I_j=(X_j,2X_j]$, $L_j=\log X_j$, $\ell_j=\log\log X_j$, and
\[
y_j=\exp(L_j/\ell_j^2),\qquad \beta_j=\frac{V(y_j)}{6/\pi^2-V(y_j)}.
\]
Fix $j_0$ such that, for $j\ge j_0$: $\ell_j>1$ (so $y_j<X_j$), $y_j\ge2$, $V(y_j)\le 3/\pi^2$ (so $0<\beta_j\le1$), and
$\ell_j^2$ exceeds the constant $2\sigma_0$ of Lemma~\ref{lem:rough}. Put $a_n=1$ for $n\le X_{j_0}$, and for $n\in I_j$
with $j\ge j_0$
\begin{equation}\label{eq:def}
a_n=1+\lambda(n)\bigl(\mathbf 1[n\text{ is }y_j\text{-rough}]-\beta_j\,\mathbf 1[n\text{ is not }y_j\text{-rough}]\bigr).
\end{equation}
In words, on integers without small prime factors $a_n$ is Selberg's example $1+\lambda(n)$. On the others a small
multiple of $\lambda$ is subtracted. The constant $\beta_j$ is chosen so that the two contributions to
$\sum a_n\mu(n)$ cancel. The construction is purely asymptotic.

\section{Tools}

\paragraph{(FL) Fundamental lemma, dimension one.}
Let $(b_m)_{m\le t}$ be non-negative with $\sum_{m\le t,\,d\mid m}b_m=Y/d+r_d$. Let $2\le y\le D^{1/2}$,
$s=\log D/\log y\ge s_0$, and $P(y)=\prod_{p\le y}p$. Then
\[
\sum_{\substack{m\le t\\ m\ y\text{-rough}}}b_m=Y\,V(y)\bigl(1+O(e^{-s})\bigr)+O\Bigl(\sum_{d\le D,\ d\mid P(y)}|r_d|\Bigr),
\]
with absolute constants. In fact \cite[Thm.~3.6]{FoN} gives the relative error
$\exp(-s\log s+s\log\log\log s+O(s))$ (for $s\ge100$), which implies the error
\[E(s):=\exp\bigl(-s\log s+O(s\log\log 3s)\bigr)\]
in place of $e^{-s}$; the weights below are those of \cite[Thm.~3.6(a)]{FoN}. Theorem~A only needs $e^{-s}$; Theorem~A$'$ uses $E(s)$. More
precisely, there are weights $\lambda_e^\pm$, supported on $e\mid P(y)$ with $e\le D$ and satisfying
$|\lambda^\pm_e|\le1$, such that $S^\pm(n):=\sum_{e\mid (n,P(y))}\lambda^\pm_e$ satisfy
$S^-(n)\le\mathbf 1[(n,P(y))=1]\le S^+(n)$ and $\sum_e\lambda_e^\pm/e=V(y)(1+O(e^{-s}))$.

\paragraph{(PNT)} $L(v)\ll v\exp(-c\sqrt{\log v})$ and $M(v)\ll v\exp(-c\sqrt{\log v})$.

\begin{lemma}\label{lem:mult}
Let $d\ge1$, $t>0$, $y\ge2$. If $d$ is $y$-rough, then
$\sum_{n\le t,\ d\mid n,\ n\ y\text{-rough}}\lambda(n)=\lambda(d)\Phi_\lambda(t/d,y)$. Otherwise the sum is $0$.
\end{lemma}

\begin{proof}
Write $n=dm$. Then $n$ is $y$-rough if and only if both $d$ and $m$ are, and $\lambda(dm)=\lambda(d)\lambda(m)$.
\end{proof}

\begin{lemma}\label{lem:rough}
There are absolute constants $\sigma_0,c>0$ such that, for $t\ge2$, $y\ge2$ and $\sigma:=\log t/(2\log y)\ge\sigma_0$:
\begin{enumerate}
\item[(a)] $\Phi(t,y)=tV(y)(1+O(e^{-\sigma}))+O(\sqrt t)$;
\item[(b)] $Q(t,y)=\Phi(t,y)+O(t/y)$;
\item[(c)] $\Phi_\lambda(t,y)\ll t e^{-\sigma}+t\exp(-c\sqrt{\log t})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Apply (FL) to $b_m=1$, with $Y=t$, $r_d=O(1)$ and $D=\sqrt t$.

(b) A non-squarefree $y$-rough $n\le t$ is divisible by $p^2$ for some $p>y$. There are at most
$\sum_{p>y}t/p^2\ll t/y$ of them.

(c) Apply (FL) to the non-negative sequences $b^\pm_m=(1\pm\lambda(m))/2$. By complete multiplicativity,
$\sum_{m\le t,\,d\mid m}b^\pm_m=\lfloor t/d\rfloor/2\pm\lambda(d)L(t/d)/2$, so $Y=t/2$ and $r_d\ll1+|L(t/d)|$. With
$D=\sqrt t$ and (PNT),
\[
\sum_{d\le\sqrt t}|r_d|\ll\sqrt t+t\log t\,\exp\bigl(-c\sqrt{\tfrac12\log t}\bigr).
\]
Now $\Phi_\lambda$ is the difference of the two sifted sums, and their main terms cancel. Finally use $V(y)\le1$ and
shrink $c$.

With the error $E(s)$ of \cite[Thm.~3.6]{FoN} the same proof gives (a) and (c) with $e^{-\sigma}$ replaced by
$E(\sigma)$.
\end{proof}

\section{Proof of Theorem A}

For $j\ge j_0$ write $\rough=\rough(j)$ for the set of $y_j$-rough integers and $\beta=\beta_j$. On $I_j$,
\eqref{eq:def} reads
\begin{equation}\label{eq:dev}
a_n-1=\lambda(n)\bigl((1+\beta)\mathbf 1_{\rough}(n)-\beta\bigr).
\end{equation}

\emph{(i)} We have $a_n\in\{1,\,1\pm1,\,1\mp\beta\}\subset[0,2]$.

\emph{(ii)} If $p\in I_j$ with $j\ge j_0$, then $p>X_j>y_j$, so $p\in\rough$ and $a_p=1+\lambda(p)=0$. Hence
$S_1(x)\le 2\sum_{p\le X_{j_0}}\log p+2\sum_{p^k\le x,\,k\ge2}\log p\ll\sqrt x$.

\emph{(iii)} Fix $0<\nu<1$, put $\varepsilon=(1-\nu)/2$, and let $x$ be large. Write
$A_d(x)-x/d=(\lfloor x/d\rfloor-x/d)+\sum_{n\le x,\,d\mid n}(a_n-1)$.
\begin{itemize}
\item The first term contributes at most $x^\nu$ in total.
\item In the second sum, the terms with $n\le X_{j_0}$ vanish. The rest splits into blocks
$E_{j,d}=\sum_{n\in I_j,\,n\le x,\,d\mid n}(a_n-1)$.
\item Blocks with $2X_j\le x^{\nu+\varepsilon}$ contribute at most $x^{\nu+\varepsilon}/d$ for each $d$, hence
$\ll x^{1-\varepsilon}\log x$ in total.
\end{itemize}
For the remaining blocks put $t_j=\min(2X_j,x)$. By \eqref{eq:dev} and Lemma~\ref{lem:mult},
\[
E_{j,d}=\lambda(d)\Bigl[(1+\beta)\mathbf 1[d\in\rough]\bigl(\Phi_\lambda(\tfrac{t_j}{d},y_j)-\Phi_\lambda(\tfrac{X_j}{d},y_j)\bigr)
-\beta\bigl(L(\tfrac{t_j}{d})-L(\tfrac{X_j}{d})\bigr)\Bigr].
\]
Both arguments $T$ satisfy $x^\varepsilon/2<T\le2X_j/d$. Moreover $\log y_j\le\log x/\ell_j^2$ and
$\ell_j\ge\log\log x+O_\nu(1)$. Hence $\sigma=\log T/(2\log y_j)\ge(\varepsilon/3)(\log\log x)^2$, and
Lemma~\ref{lem:rough}(c) with (PNT) gives
\[
|\Phi_\lambda(T,y_j)|+|L(T)|\ll T\bigl(e^{-(\varepsilon/3)(\log\log x)^2}+e^{-c\sqrt{\varepsilon\log x/2}}\bigr)\ll_{\nu,B}T(\log x)^{-B-1}.
\]
Summing over the blocks (using $\sum_{X_j<x}X_j<2x$) and then over $d\le x^\nu$ gives $\ll x(\log x)^{-B}$.

\emph{(iv)} Since $\mu\lambda=\mu^2$, \eqref{eq:dev} gives
\[
P(x)=M(x)+\sum_{j\ge j_0,\ X_j<x}\bigl(F_j(t_j)-F_j(X_j)\bigr),\qquad F_j(t):=(1+\beta)Q(t,y_j)-\beta Q(t).
\]
For $t\in[X_j,2X_j]$ we have $\sigma\ge\ell_j^2/2$. Lemma~\ref{lem:rough}(a),(b) and $Q(t)=6t/\pi^2+O(\sqrt t)$
then give
\[
F_j(t)=t\Bigl[(1+\beta)V(y_j)-\frac{6\beta}{\pi^2}\Bigr]+O\bigl(te^{-\ell_j^2/2}+\sqrt t+t/y_j\bigr).
\]
The bracket vanishes by the choice of $\beta$. So $|F_j(t)|\ll X_j(e^{-\ell_j^2/2}+X_j^{-1/2}+e^{-L_j/\ell_j^2})$.
\begin{itemize}
\item Blocks with $X_j\le\sqrt x$ contribute $\ll\sqrt x$.
\item For the others, $\ell_j\ge\log\log x-1$, so the bracket is $\ll_B(\log x)^{-B}$.
\end{itemize}
Together with $M(x)\ll_B x(\log x)^{-B}$ this proves (iv). \qed

\section{M\"obius cancellation in progressions: two bounds on the threshold}

Right after his question Ford proposes a stronger hypothesis, suggested by Hooley: the parity bias should be small in
arithmetic progressions on average \cite[pp.~3--4]{Fo05}. For a level $D=D(x)$ and an error $\eta(x)$ we write
\[
H(D,\eta):\qquad \sum_{d\le D}\Bigl|\sum_{n\le x,\ d\mid n}\mu(n)a_n\Bigr|\le\eta(x)\quad\text{for all large }x.
\]
This is Hooley's condition as printed in \cite{Fo05}, with $D=x^\alpha$ and $\eta=O_B(x(\log x)^{-B})$. The term
$d=1$ is (1.6).

Ford remarks that his Theorem~1 sequences, which satisfy $R(\nu)$ for one fixed $\nu$, satisfy Hooley's condition for
every fixed $\alpha<1-\nu$, and that ``the case $\alpha+\nu>1$ remains open'' \cite[p.~4]{Fo05}. As printed, the remark
cannot include the term $d=1$: Ford also says that these sequences have a large global parity bias (1.5). This is
noted in \cite{Aq1}. We do not use the remark.

Two recent unrefereed preprints by Aquila treat neighbouring questions.
\begin{itemize}
\item \cite{Aq1} works in Ford and Maynard's framework, with Type~I level $1/2$ and Type~II information added.
\item \cite{Aq2} claims, for a fixed ordinary level $\gamma<1$, that signed data below $1-\gamma$ force the prime
asymptotic. Its hypotheses are interval-maximal and divisor-weighted forms of $R$ and $H$.
\end{itemize}
Neither addresses Theorem~A or Theorem~A$'$. If \cite[Thm.~6]{Aq2} is correct, it implies a variant of
Proposition~B below under those stronger hypotheses.

The sequence of Theorem~A fails $H(D,\cdot)$ already at $D=2$. In a block $I_j$ every even $n$ is non-rough, so
$a_n=1-\beta_j\lambda(n)$ there. The inner sum for $d=2$ is therefore $\asymp\sum_j\beta_jX_j\asymp x(\log\log x)^2/\log x$. This is
$\gg x/\log x$, so Theorem~A also fails the weaker condition of Proposition~B.
The following two results bound the threshold for the level $D$ from both sides.

\subsection{A lower bound: no primes with Hooley's condition up to $x^{1/(7\log\log x)}$}

Modify the construction of \S2 by adding a second scale. For $j\ge j_0$ let
\[
y_1(j)=X_j^{1/\ell_j},\qquad y_2(j)=X_j^{1/(3\ell_j)},\qquad \alpha_j=\frac{V(y_1)}{V(y_2)-V(y_1)}.
\]
On $I_j$ put
\[
a'_n=1+\lambda(n)\bigl(\mathbf 1_{\rough_1}(n)-\alpha_j\mathbf 1_{\rough_2\setminus\rough_1}(n)\bigr),
\]
where $\rough_i$ is the set of $y_i(j)$-rough integers, and put $a'_n=1$ for $n\le X_{j_0}$. By Mertens' theorem $V(y_2)/V(y_1)\to3$. We choose $j_0$ so that this ratio is at
least $2$, which gives $0<\alpha_j\le1$, and so that $\ell_j\ge\max(2\sigma_0,4)$.

\begin{theoremAp}
The sequence $(a'_n)$ satisfies (i)--(iv) of Theorem~A. It also satisfies
\[H\bigl(x^{1/(7\log\log x)},\,O_B(x(\log x)^{-B})\bigr)\quad\text{for every }B>0.\]
\end{theoremAp}

\begin{proof}
(i) and (ii) hold as before, because the two indicators are disjoint.

For (iii), replace \eqref{eq:dev} by
\[
a'_n-1=\lambda(n)\bigl((1+\alpha_j)\mathbf 1_{\rough_1}-\alpha_j\mathbf 1_{\rough_2}\bigr).
\]
Lemma~\ref{lem:mult} applies to both scales. The argument of \S4 goes through with one change. Now
$\log y_1(j)\le\log x/\ell_j$, so for the large blocks
\[
\sigma=\frac{\log T}{2\log y_1(j)}\ge\frac{\varepsilon}{3}\log\log x.
\]
Lemma~\ref{lem:rough}(c) with the error $E(\sigma)$ then gives
\[
|\Phi_\lambda(T,y_1)|\ll T(\log x)^{-(\varepsilon/3)\log\log\log x\,(1+o(1))}+T e^{-c\sqrt{\varepsilon\log x/2}}\ll_{\nu,B}T(\log x)^{-B-1}.
\]
For $y_2$ the parameter $\sigma$ is three times larger.

For (iv), take $F_j(t)=(1+\alpha_j)Q(t,y_1)-\alpha_jQ(t,y_2)$. Its main term is
$t[(1+\alpha_j)V(y_1)-\alpha_jV(y_2)]=0$. The errors are
$\ll t\bigl(V(y_1)E(\sigma_1)+\alpha_jV(y_2)E(\sigma_2)\bigr)+\sqrt t+t/y_2$, with $\sigma_1\ge\ell_j/2$ and
$\sigma_2\ge3\ell_j/2$. Here $\alpha_jV(y_2)\le2V(y_1)\le 2$ and $E(\ell_j/2)=(\log X_j)^{-(1/2)\log\ell_j(1+o(1))}$, so
the errors are $\ll_B X_j(\log x)^{-B}$ when $X_j>\sqrt x$.

Hooley's condition. Let $D=x^{1/(7\log\log x)}$, $1<d\le D$, and let $q$ be a prime factor of $d$.
\begin{itemize}
\item Consider a block with $X_j>\sqrt x$, including the partial last block. There $\ell_j\le\log\log x$, so
$y_2(j)=X_j^{1/(3\ell_j)}>x^{1/(6\log\log x)}>D\ge q$.
\item Hence no multiple of $d$ in such a block is $y_2(j)$-rough, and $a'_n=1$ on all of them. (This step is
formalised; see the appendix.)
\item The blocks with $X_j\le\sqrt x$ lie below $2\sqrt x$. Therefore
\[
\sum_{n\le x,\,d\mid n}\mu(n)a'_n=\mu(d)\sum_{m\le x/d,\,(m,d)=1}\mu(m)+O(\sqrt x/d).
\]
\item The Dirichlet series identity $\sum_{(m,d)=1}\mu(m)m^{-s}=\zeta(s)^{-1}\sum_{k\mid d^\infty}k^{-s}$ applies. Split
at $k=\sqrt{x/d}$ and use (PNT) for $k\le\sqrt{x/d}$ and Rankin's trick for $k>\sqrt{x/d}$. The inner sum is then
$\ll(x/d)e^{-c\sqrt{\log x}}\log\log(3d)+(x/d)^{3/4}e^{O(\omega(d))}$.
\item Sum over $d\le D=x^{o(1)}$ and include $d=1$, which is (iv). The total is $\ll_B x(\log x)^{-B}$. \qedhere
\end{itemize}
\end{proof}

\subsection{An upper bound in Bombieri's regime: level $x^\alpha$ forces primes}

\begin{propB}
Let $0\le a_n\le2$ satisfy $R(\nu)$ for every $\nu<1$. Suppose that for some fixed $\alpha\in(0,1)$ the condition
$H(x^\alpha,\eta)$ holds with $\eta(x)=o(x/\log x)$. Then $S_1(x)\sim x$.
\end{propB}

\begin{proof}
\emph{Step 1: Bombieri's parametrisation.} Under these hypotheses Tao's axioms (i)--(iv) \cite[\S2]{Ta16} hold with
$C=1$ and $g\equiv1$.

We use Tao's notation. $\Delta_r$ is the ordered simplex
$\{t_1+\dots+t_r=1,\ 0\le t_1\le\dots\le t_r\}$, with the measure $dt_1\cdots dt_{r-1}/(t_1\cdots t_r)$. The variable
$\delta_x$ is defined by $S_1(x)=(\delta_x+o(1))x$.

Tao shows \cite[\S2, after Theorem~1]{Ta16} that, for each fixed $r\ge1$ and each continuous $g_r$ compactly supported
in the interior of $\Delta_r$,
\[
\sum_{\substack{n=p_1\cdots p_r\le x\\ p_1<\dots<p_r}}a_n\,g_r\Bigl(\frac{\log p_1}{\log n},\dots,\frac{\log p_r}{\log n}\Bigr)
=\bigl(c_r(\delta_x)+o(1)\bigr)\int_{\Delta_r}g_r\ \frac{x}{\log x},
\]
where $c_r=\delta_x$ for odd $r$ and $c_r=2-\delta_x$ for even $r$, and, after an $o(1)$ adjustment, $0\le\delta_x\le2$.
For $a_n\equiv1$ the same holds with $c_r=1$. In fact, for $a\equiv1$ the prime number theorem and induction on $r$
give the asymptotic with $\int_\Omega$ for the indicator of every Jordan-measurable $\Omega\subset\Delta_r$.
For $r=1$ ($\Delta_1$ is a point with unit mass), the statement is
$\sum_{p\le x}a_p=(\delta_x+o(1))x/\log x$. This follows from $S_1(t)=(\delta_t+o(1))t$, by partial summation and
the bound $S_1(t)\le 2t$.

\emph{Step 2: from $H$ to M\"obius sums over rough numbers.} Fix $s\ge s_0$ and put $y=x^{\alpha/s}$. Let
$\lambda^\pm_e$ and $S^\pm$ be the fundamental-lemma weights at level $x^\alpha$ from \S3. Since
$|\mu(n)a_n|\le a_n$ and $S^-\le\mathbf 1_{(n,P(y))=1}\le S^+$,
\[
\Bigl|\sum_{\substack{n\le x\\ n\ y\text{-rough}}}\mu(n)a_n-\sum_e\lambda^+_e\sum_{n\le x,\,e\mid n}\mu(n)a_n\Bigr|
\le\sum_{n\le x}a_n\bigl(S^+(n)-S^-(n)\bigr).
\]
By $R(\alpha)$ and (FL), the right-hand side is $\ll xV(y)e^{-s}+o(x/\log x)$. The subtracted sum is at most $\eta(x)$,
because $|\lambda^+_e|\le1$. Hence
\begin{equation}\label{eq:H-rough}
\Bigl|\sum_{\substack{n\le x\\ n\ y\text{-rough}}}\mu(n)a_n\Bigr|\ll\frac{x\,s\,e^{-s}}{\alpha\log x}+o\Bigl(\frac{x}{\log x}\Bigr).
\end{equation}
The sequence $a_n\equiv1$ satisfies $H(x^\alpha,\,O(xe^{-c_\alpha\sqrt{\log x}}))$ with $c_\alpha>0$ depending on
$\alpha$. This is the computation in the proof of Theorem~A$'$, which applies for $d\le x^\alpha$ because $x/d\ge x^{1-\alpha}$
and the Rankin tail is $\ll x^{(3+\alpha)/4+\varepsilon}$. So \eqref{eq:H-rough} holds for it as well.

\emph{Step 3: comparison.} Put $u=s/\alpha$. Since $\mu$ vanishes on non-squarefree $n$, the relevant $y$-rough
$n\le x$ are the products $p_1<\dots<p_r$ of $r<u$ primes, all exceeding $x^{1/u}$, and $\mu(n)=(-1)^r$. The terms with
$n\le x^{1-\eta'}$ contribute $O(x^{1-\eta'})$. For the remaining $n$, the condition $p_i>x^{1/u}$ lies within
$O(\eta')$ of the condition $t_i>1/u$.

For $r\ge2$, approximate the indicator of $\{t_1>1/u\}\cap\Delta_r$ by a continuous function $g_r$ that is compactly
supported in the interior and agrees with the indicator outside a layer $\Omega_r$. This layer contains:
\begin{itemize}
\item a neighbourhood of the faces $t_i=t_{i+1}$;
\item the set $1/u<t_1\le1/(u(1-\eta'))$, where the conditions $p_1>x^{1/u}$ and $t_1>1/u$ can disagree;
\end{itemize}
and it has measure $O_u(\eta')$. The $n$ with shape in $\Omega_r$ contribute $O_u(\eta'x/\log x)$, for $a$ and for
$1$, by the bound $a_n\le2$ and the asymptotic for $a\equiv1$ on Jordan-measurable sets. Applying Step~1 to $a$ and to $1$ and letting $\eta'\to0$,
\[
\sum_{\substack{n\le x\\ n\ y\text{-rough}}}\mu(n)(a_n-1)=\sum_{r<u}(-1)^r\bigl(c_r(\delta_x)-1\bigr)I_r(u)\frac{x}{\log x}+o_u\Bigl(\frac{x}{\log x}\Bigr),
\]
where $I_r(u)$ is the measure of $\{t_1>1/u\}\cap\Delta_r$, and $I_1=1$. Now $(-1)^r(c_r-1)=1-\delta_x$ for every $r$,
so the right-hand side is $(1-\delta_x)\Theta(u)x/\log x$ with $\Theta(u)=\sum_{r<u}I_r(u)\ge I_1=1$. (In fact
$\Theta(u)=u\,\omega(u)$, with $\omega$ Buchstab's function, but $\Theta\ge1$ is all that is used.) With
\eqref{eq:H-rough} for $a$ and for $1$ this gives
\[
|1-\delta_x|\ll u\,e^{-\alpha u}+o_u(1).
\]
Letting $x\to\infty$ and then $u\to\infty$ gives $\delta_x\to1$.
\end{proof}

\begin{remark}[Status and credit]
Step~1 is Bombieri's theorem, here taken from Tao's exposition. Steps~2 and~3 are a routine transfer. The mechanism is
that of Murty and Vatwani \cite[Thm.~1.1 and p.~646]{MV17}. They assume Elliott--Halberstam for primes at level
$x^\theta$ and a M\"obius-twisted analogue for $\Lambda(n)\mu(n+h)$ at level $x^{1-\theta}$; with $\theta$ close to $1$
the twisted level is $x^\varepsilon$, and the twin prime asymptotic reduces to one global sum. A stronger statement at
a fixed ordinary level is claimed in \cite[Thm.~6]{Aq2}. We do not claim Proposition~B as new.

Proposition~B settles one special case of the case $\alpha+\nu>1$ that Ford leaves open: $R(\nu)$ for every
$\nu<1$, the prime sum $k=1$, and error $o(x/\log x)$. With $R(\nu)$ for one fixed $\nu$ only, Bombieri's
parametrisation is not available \cite[Remark~4]{Ta16}, and the question remains open.

Step~3 also gives the correct form of the ``rough-M\"obius'' criterion, which compares with $a\equiv1$. Under $R(\nu)$
for every $\nu<1$ and $0\le a_n\le2$, for any one fixed $u>1$, we have $S_1(x)\sim x$ if and only if
$\sum_{n\le x,\ x^{1/u}\text{-rough}}\mu(n)(a_n-1)=o(x/\log x)$. Without the subtraction the criterion is false. Take $a\equiv1$ and
$u<2$: the sum is $1-\pi(x)+\pi(x^{1/u})\sim-x/\log x$.
\end{remark}

\subsection{What is and is not settled}

Assume $0\le a_n\le2$ and $R(\nu)$ for every $\nu<1$. The table summarises the results.

\begin{center}
\begin{tabular}{@{}lc@{}}
\toprule
M\"obius information & primes forced?\\
\midrule
global only, (1.6) & no (Theorem A)\\
progressions $0\bmod d$, $d\le x^{1/(7\log\log x)}$, error $x(\log x)^{-B}$ & no (Theorem A$'$)\\
progressions $0\bmod d$, $d\le x^{1/(7u)}$, $u$ regular with $u\log u/\log\log x\to\infty$ & no (Theorem A$''$)\\
progressions $0\bmod d$, $d\le x^{\alpha}$, fixed $\alpha>0$, error $o(x/\log x)$ & yes (Proposition B)\\
\bottomrule
\end{tabular}
\end{center}

Write the level as $D=x^{1/u}$. The two results above give: $u$ bounded forces primes, and $u=7\log\log x$ does
not. The next two statements sharpen both sides.

\begin{theoremApp}[Theorem~A$'$ at smaller levels]\label{thm:App}
Let $u(x)$ be non-decreasing, with $u(x)\le(\log\log x)^2$, $u(x^{1/4})\ge u(x)/2$ for large $x$, and
\[
\frac{u(x)\log u(x)}{\log\log x}\to\infty.
\]
Build $(a'_n)$ as in Theorem~A$'$, with $y_1(j)=X_j^{1/u(X_j)}$ and $y_2(j)=X_j^{1/(3u(X_j))}$. Then $(a'_n)$ satisfies
(i)--(iv) of Theorem~A and $H\bigl(x^{1/(7u(x))},O_B(x(\log x)^{-B})\bigr)$ for every $B$.
\end{theoremApp}

\begin{proof}
Follow the proof of Theorem~A$'$ with $\ell_j$ replaced by $u_j=u(X_j)$.
\begin{itemize}
\item In (iii), large blocks have $X_j\ge x^{\nu+\varepsilon}/2\ge x^{1/4}$, since $\nu+\varepsilon=(1+\nu)/2>1/2$. So $u_j\ge u(x)/2$ and $\sigma\ge(\varepsilon/3)u_j\ge(\varepsilon/6)u(x)$. Hence
$E(\sigma)=\exp(-(\varepsilon/6)u\log u\,(1+o(1)))$, which is $\ll_B(\log x)^{-B-1}$ because $u\log u/\log\log x\to\infty$.
\item In (iv), $\sigma_1\ge u_j/2$ and the same conclusion holds.
\item The bound $u\le(\log\log x)^2$ keeps $t/y_2\le t\exp(-\log X_j/(3(\log\log x)^2))$ negligible.
\item Hooley: for $X_j>\sqrt x$ we have $u_j\le u(x)$, so $y_2(j)\ge x^{1/(6u(x))}>x^{1/(7u(x))}$. The rest is unchanged.
\qedhere
\end{itemize}
\end{proof}

So $u$ may be as small as $(\log\log x)/(\log\log\log x)^{1-\kappa}$ for any fixed $\kappa>0$. Our estimates for this
construction need $E(\sigma)$ at $\sigma\asymp u$ to beat every power of $\log x$, which is what forces
$u\log u\gg\log\log x$. We have not proved a matching lower bound for the Type~I errors of
$\lambda\mathbf 1_{y\text{-rough}}$ at large $\sigma$, so we do not claim that the construction cannot go further.

\begin{propBp}[Proposition~B at slowly shrinking levels]\label{prop:Bp}
Let $(a_n)$ be as in Proposition~B, but without the condition $H$. There is a function $u_a(x)\to\infty$, depending
on $(a_n)$, with the following property. If $H\bigl(x^{1/u(x)},o(x/\log x)\bigr)$ holds for some $u(x)\le u_a(x)$, then
$S_1(x)\sim x$.
\end{propBp}

\begin{proof}
Since $H(D,\eta)$ for a level $D$ implies $H(D',\eta)$ for every $D'\le D$, it suffices to treat $u=u_a$. For an
integer $U\ge2$ let $\varepsilon_U(x)$ be the supremum, over $1\le r<U$, of the absolute errors (in units of
$x/\log x$) in Step~1 and in the layer approximation of Step~3, for $a$ and for $1$, with $y=x^{1/U}$. For each fixed $U$,
$\varepsilon_U(x)\to0$. Put $\bar\varepsilon_U=\max_{2\le U'\le U}\varepsilon_{U'}$, a maximum over finitely many
integers, which is non-decreasing in $U$ and still tends to $0$ for each fixed $U$. By a diagonal choice there is an
integer-valued $U_a(x)\to\infty$, with $U_a(x)\le\log x$, such that $\bar\varepsilon_{U_a(x)}(x)\to0$. Let $u_a$ satisfy
$u_a\cdot\lceil2\log u_a\rceil\le U_a$ and $u_a\to\infty$, and put $s=\lceil 2\log u_a\rceil$ and $U=u_as$.

Run Steps~2 and~3 of Proposition~B with level $D=x^{1/u_a}$ and $y=D^{1/s}=x^{1/U}$. Step~2 uses (FL) at level
$x^{1/u_a}$ with $s\to\infty$, and $R(1/2)$ for its remainder. This gives
\[
|1-\delta_x|\ll U e^{-s}+\bar\varepsilon_{U_a}(x)+\frac{\eta(x)\log x}{x}\ll\frac{\log u_a}{u_a}+o(1)\to0.
\]
\end{proof}

Proposition~B$'$ depends on the sequence. Heuristically, $u_a$ is governed by the rate at which the $o(1)$ terms of
Bombieri's theorem decay for $(a_n)$, and so by the rates in $R(\nu)$, in $\nu$ and in $B$. For the sequences of
Theorem~A$''$, $u_a<7u$ infinitely often. So Proposition~B$'$ gives no sequence-independent threshold. We do not know
whether one exists.

\begin{remark}[A question]\heur
Theorem~A$''$ reaches $u\approx\log\log x/(\log\log\log x)^{1-\kappa}$ from below. From above, one would need a version
of Bombieri's theorem that is effective in the number $r\le U$ of prime factors, for sequences satisfying $R(\nu)$
with explicit rates. We have not proved one, and we do not know where it would land. A rough count suggests a value
of $u$ within a power of $\log\log\log x$ of the lower side. Whether the two sides meet is open.
\end{remark}

For twin primes ($a_n=\Lambda(n-2)$, which is unbounded and has local densities other than $1/d$) we have not proved
the analogues of the two ``no'' rows. The ``yes'' row has an analogue there: Murty and Vatwani's theorem, under the
full Elliott--Halberstam conjecture.

\section{Remarks}

\begin{remark}[Where the parity defect sits]
In Theorem~A the compensation lives on integers that have a prime factor $\le y_j$. In Theorem~A$'$ it is moved to
integers whose least prime factor lies in $(y_2,y_1]$. This is what hides it from moduli below $y_2$. A single scale
suffices for Theorem~A. The second scale is what Theorem~A$'$ needs.
\end{remark}

\begin{remark}[What is new]
The ingredients are standard:
\begin{itemize}
\item Selberg's example $1+\lambda(n)$;
\item its localisation to rough numbers, with the fundamental lemma for the Type~I data (used as a heuristic step in
\cite[\S6.3]{FM24});
\item Bombieri's parametrisation.
\end{itemize}
The new steps are the compensation by $-\beta\lambda(n)$ on non-rough integers and its two-scale form. The first
answers Ford's $k=1$ question; we have not found an earlier answer in the literature citing \cite{Fo05}. Both are elementary once seen.
\end{remark}

\appendix
\section{Formalisation}
The exact identities behind the constructions are proved in Lean~4 with Mathlib, with no \texttt{sorry} and only the
standard axioms. The Lean weight is $w(n)=1+\lambda(n)\mathbf 1_{\rough_1}(n)-\alpha\lambda(n)\mathbf 1_{\rough_2\setminus\rough_1}(n)$
for thresholds $y_2\le y_1$ in $\mathbb N$ and real $\alpha$. With $y_2=0$ every $n\ge1$ is $0$-rough, and $w$ is the
one-scale weight \eqref{eq:def}. The theorems are:
\begin{itemize}
\item \texttt{twoScale\_bounds}: $0\le w\le2$ for $0\le\alpha\le1$;
\item \texttt{twoScale\_prime}: $w(p)=0$ for primes $p>y_1$;
\item \texttt{twoScale\_moebius\_sum}: $\sum_{n\le x}w(n)\mu(n)=\sum_{n\le x}\mu(n)+Q_1-\alpha(Q_2-Q_1)$, where $Q_i$ counts
the squarefree $y_i$-rough $n\le x$;
\item \texttt{moebius\_mul\_liouville}: $\mu\lambda=\mu^2$;
\item \texttt{sum\_rough\_multiples\_of\_rough} and \texttt{sum\_rough\_multiples\_of\_not\_rough}: Lemma~\ref{lem:mult};
\item \texttt{twoScale\_eq\_one\_of\_small\_prime\_dvd}: $w=1$ on multiples of a prime $q\le y_2$.
\end{itemize} The fundamental lemma and the prime number theorem are not formalised.

\section*{Disclosure of AI use}
The constructions, proofs and literature searches in this note were developed with AI assistance (Claude, Anthropic).
The exact identities behind the constructions are formally verified in Lean~4/Mathlib. The analytic inputs (the
fundamental lemma of the sieve and the prime number theorem with classical error term) are not formalised.


\begin{thebibliography}{99}
\bibitem{Aq1} W. Aquila, Hooley's twisted cancellation below level $4/15$ does not force primes, hexagonmath.org, hexagon:2611.00798v1 (2026), unrefereed preprint.
\bibitem{Aq2} W. Aquila, The least cap for removing primes below the square-root twisted level, hexagonmath.org, hexagon:2611.01251v1 (2026), unrefereed preprint.
\bibitem{Fo05} K. Ford, On Bombieri's asymptotic sieve, Trans.\ Amer.\ Math.\ Soc.\ 357 (2005), 1663--1674; arXiv:math/0401215.
\bibitem{FoN} K. Ford, Sieve methods, lecture notes, University of Illinois, 2023.
\bibitem{FM24} K. Ford, J. Maynard, On the theory of prime producing sieves, arXiv:2407.14368 (2024).
\bibitem{MV17} M. R. Murty, A. Vatwani, Twin primes and the parity problem, J.\ Number Theory 180 (2017), 643--659.
\bibitem{Ta16} T. Tao, Notes on the Bombieri asymptotic sieve, blog post, 17 July 2016, \url{https://terrytao.wordpress.com/2016/07/17/notes-on-the-bombieri-asymptotic-sieve/}.
\end{thebibliography}
\end{document}